\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\ep}{\varepsilon}
\newcommand{\dd}{\mathrm{d}}
\title{A Quartic-Degenerate Local Hawking--Moss Branch with Two Gravitating Scalars}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the side of a quartic-degenerate local bifurcation in a regular compact \(O(4)\)-invariant Euclidean Einstein--two-scalar system. For a specified positive portal coupling, the cubic solvability coefficient vanishes and the first nonzero mass displacement is \(1492\varepsilon^4/715275\), strictly positive. A regular-pole contraction and an equatorial implicit-function argument establish an actual analytic branch rather than a formal ansatz. The coefficient is computed with the moving proper-time pole retained and independently verified in conformal gauge, including the gravitational constraint. This is a local bifurcation, not a global decay or action-dominance criterion.
\end{abstract}

\section{Model and result}
The single-field near-Hawking--Moss cubic solvability condition, including gravitational backreaction, was obtained in \cite[Eq.~(20)]{BD}. For two coupled scalars the cubic coefficient may vanish at a positive portal coupling. We compute the next coefficient for one fixed gravitating benchmark.

Normalize the barrier-top curvature scale to \(H_{\rm top}=1\). Take \(\kappa=8\pi G=1/10\), \(\lambda=1/2\), a heavy squared mass equal to one, and the potential
\begin{equation}\label{V}
 V(\phi,\chi)=\frac{3}{\kappa}+W,\qquad
 W=-\frac{\beta}{2}\phi^2+\frac{\lambda}{4}\phi^4
      +\frac{\chi^2}{2}+\frac{\alpha}{2}\phi^2\chi .
\end{equation}
The coupling \(\alpha\ge0\) is fixed on each branch and \(\beta\) varies near 4. We use a real \(O(4)\)-invariant metric
\(g=\dd\tau^2+a(\tau)^2\dd\Omega_3^2\).
Require two regular poles with \(a=0,\ \dot a=\pm1,\ \dot\phi=\dot\chi=0\) and \(a>0\) between them. Dots denote proper radial distance derivatives. The branch considered here has \(a,\chi\) even and \(\phi\) odd under reflection about the equator. The Hawking--Moss solution is \(a=\sin\tau,\ \phi=\chi=0\) with pole separation \(\pi\).

Let \(2T\) denote the actual pole separation, \(\ell=2T/\pi,\ \theta=\tau/\ell,\ x=\cos\theta\). Our amplitude is the round \(l=1\) projection
\begin{equation}\label{amp}
 \ep=\Pi\phi,\qquad \Pi g=\frac{15}{4}\int_{-1}^{1}(1-x^2)x\,g(x)\,\dd x.
\end{equation}
In particular \(\Pi x=1\).

\begin{theorem}\label{thm}
For each fixed \(\alpha\) near \(\sqrt{671/255}\), there is a locally unique small analytic branch in the above reflection class, parametrized by \(\ep\), with \(\phi=\ep x+O(\ep^3)\). Its parameter satisfies
\[
 \beta(\ep)=4+\left(\frac{61}{210}-\frac{17\alpha^2}{154}\right)\ep^2
             +O(\ep^4).
\]
At precisely \(\alpha^2=671/255\),
\begin{equation}\label{answer}
 \boxed{\ \beta(\ep)=4+\frac{1492}{715275}\ep^4+O(\ep^6)\ }.
\end{equation}
Thus this degenerate branch lies on the \(\beta>4\) side for all sufficiently small nonzero real \(\ep\).
\end{theorem}
The uniqueness concerns the specified local parity branch, not all asymmetric compact solutions. The assumption \eqref{V} is local: we impose no global metastable vacuum or large-field stabilization.

\section{Regular Einstein equations and analytic existence}
For a radial coordinate \(t\) with lapse \(N\), the reduced Euclidean action, with the unit-three-sphere volume removed, is
\[
 I=\int\left[
 a^3\left(\frac{\phi_t^2+\chi_t^2}{2N}+NV\right)
 -\frac3\kappa a\left(\frac{a_t^2}{N}+N\right)
 \right]\dd t.
\]
Vary the scalars and lapse before fixing \(N=1\). The scalar laws, acceleration equation and lapse constraint are
\begin{align}
 \ddot y+3(\dot a/a)\dot y&=V_y,\quad y=\phi,\chi,\label{scalar}\\
 \ddot a&=-\frac{\kappa}{3}a(\dot\phi^2+\dot\chi^2+V),\label{acc}\\
 \dot a^2&=1+\frac{\kappa}{3}a^2[(\dot\phi^2+\dot\chi^2)/2-V].\label{fried}
\end{align}
Indeed the metric Euler equation is
\((2a\ddot a+\dot a^2-1)/\kappa+a^2[(\dot\phi^2+\dot\chi^2)/2+V]=0\);
using \eqref{fried} gives \eqref{acc}. Conversely, write \(K=\dot\phi^2+\dot\chi^2\). Equations \eqref{scalar} give \((K/2-V)^{\cdot}=-3\dot a K/a\), so \eqref{scalar}--\eqref{acc} imply that the difference of the two sides of \eqref{fried} is constant. The regular north pole fixes it to zero. This preserves the lapse constraint without dividing by \(\dot a\) at the equator.

\subsection{The pole problem}
Set \(p=\phi(0),\ q=\chi(0)\). To solve the regular north pole, write \(a(t)=tA(t)\) with \(A(0)=1\). For a scalar \(y\) define
\[
 F_y(t)=t A(t)^{-3}\int_0^1 u^3 A(tu)^3 V_y(\phi(tu),\chi(tu))\,\dd u.
\]
The regular integral equations are
\begin{align}
 y(t)&=y(0)+t\int_0^1 F_y(tu)\,\dd u,\label{yint}\\
 A(t)&=1-\frac{\kappa t^2}{3}\int_0^1(1-u)u A(tu)
       [F_\phi(tu)^2+F_\chi(tu)^2+V(tu)]\,\dd u.\label{aint}
\end{align}
These come from integrating \((a^3\dot y)^{\cdot}=a^3V_y\) and \eqref{acc} with the north-pole data. On a small complex disk of radius \(r\), use the sup norm on even holomorphic functions (continuous on the closed disk) in a ball about \(1,p,q\), with \(|A-1|\le1/2\). Polynomial forces and the inversion \(A^{-3}\) are bounded and Lipschitz uniformly over a small parameter polydisk. Thus \(F_y\) has size and Lipschitz constant \(O(r)\), and the maps \eqref{yint}--\eqref{aint} have deviations and Lipschitz constants \(O(r^2)\). For sufficiently small fixed \(r\) they are contractions into the ball. Uniform convergence of the holomorphic iterates gives a jointly analytic solution in \(t,p,q,\beta,\alpha\) near the north pole. Its metric and scalar fields extend smoothly across the pole in polar Cartesian coordinates since \(a=t+O(t^3)\) is odd and the scalars are even. Analytic ordinary differential equation dependence continues the solution to a neighborhood of the reference equator because there \(a\) stays strictly positive.

\subsection{Equatorial conditions}
Let \(T=T(p,q,\beta)\) be the nearby point with \(\dot a(T)=0\). It is analytic since \(\ddot a(\pi/2)=-1\) on the reference solution. We impose \(\dot\chi(T)=0\) and \(\phi(T)=0\). The derivative of \(\dot\chi(T)\) with respect to \(q\) at the trivial solution is \(j'(\pi/2)>0\), where
\[
 (\sin^3 t\,j')'=\sin^3t\,j,\qquad j(0)=1,\quad j'(0)=0.
\]
Here primes denote \(t\)-derivatives only in this shooting calculation. Before any hypothetical first zero of \(j\), integration gives \(j'>0\), which rules out a first zero. Hence the first condition solves for \(q=q(p,\beta)\), analytic and even in \(p\) by the \(\phi\mapsto-\phi\) symmetry; \(q(0,\beta)=0\).

The remaining equation is \(h(p,\beta)=\phi(T(p,q(p,\beta),\beta))=0\). This analytic function is odd in \(p\), so \(h/p\) extends analytically across \(p=0\). Its value there is \(v_\beta(\pi/2)\), where
\[
 (\sin^3t\,v_\beta')'+\beta\sin^3t\,v_\beta=0,\qquad
 v_\beta(0)=1,\quad v_\beta'(0)=0.
\]
At \(\beta=4\), \(v_4=\cos t\). Differentiation in \(\beta\) gives \(z=\partial_\beta v_\beta|_4\) satisfying the \(\beta=4\) equation with source \(-\sin^3t\cos t\) and homogeneous north data. The Wronskian identity gives
\[
 [\sin^3t(v_4z'-zv_4')]_0^{\pi/2}
 =-\int_0^{\pi/2}\sin^3t\cos^2t\,\dd t=-\frac2{15},
\]
so \(z(\pi/2)=-2/15\). Therefore the second condition gives an even analytic \(\beta(p)\) by the implicit-function theorem applied to \(h/p\). This transversality is independent of the cubic coefficient, even when it vanishes. All arguments apply locally in \(\alpha\) as well.

Reflection of \(a,\chi\) evenly and \(\phi\) oddly across \(T\) is an analytic extension by uniqueness of the regular interior initial-value problem; the three matching conditions ensure matching values and velocities. It gives a second regular pole with \(\dot a=-1\), both scalar velocities zero and \(a>0\) between the poles. Equation \eqref{fried} holds throughout. Thus genuine real compact solutions have been constructed. In the fixed coordinate \(\theta=\tau/\ell\), \(\ep=p+O(p^3)\) since the linearized field is \(p\cos\theta\) and \(\ell=1+O(p^2)\). The even analytic pole profiles and ordinary interior analytic flow yield analytic parameter dependence on the whole closed fixed interval; the inverse amplitude coordinate is analytic and odd. In particular \(\beta(\ep)\) is even analytic, so the expansions below have actual Taylor remainders.

\section{Fixed-pole equations and the cubic degeneracy}
Put \(A_p=\alpha^2,\ \psi=\chi/\alpha\) for \(\alpha>0\), \(z=\ell^2\), and \(a=\ell\sin\theta\,f(x)\). Then \(f(\pm1)=1\) by physical pole regularity. Denote the operators
\[
 L=(1-x^2)\partial_x^2-4x\partial_x,\quad
 D=(1-x^2)\partial_x^2-3x\partial_x .
\]
With \(W=-\beta\phi^2/2+\lambda\phi^4/4+A_p\psi^2/2+A_p\phi^2\psi/2\), direct substitution gives the exact equations (primes henceforth mean \(x\)-derivatives)
\begin{align}
 L\phi+3(1-x^2)\frac{f'}f\phi'+z(\beta\phi-\lambda\phi^3-A_p\phi\psi)&=0,\label{fixed1}\\
 L\psi+3(1-x^2)\frac{f'}f\psi'-z(\psi+\phi^2/2)&=0,\label{fixed2}\\
 Df+(z-1)f+\frac{\kappa}3 f\big[(1-x^2)(\phi'^2+A_p\psi'^2)+zW\big]&=0.\label{fixed3}
\end{align}
In particular \(a_{\theta\theta}=\ell\sin\theta(Df-f)\); the pole-length factor must not be held fixed. The physical constraint in these variables, with \(K_x=(1-x^2)(\phi'^2+A_p\psi'^2)\), is
\begin{equation}\label{fixedC}
 [xf-(1-x^2)f']^2
 =1+\frac{\kappa}{3}(1-x^2)f^2[K_x/2-z(3/\kappa+W)].
\end{equation}

Parity and the amplitude definition give convergent local parameter expansions
\begin{align*}
 \phi&=\ep x+\ep^3P_3+\ep^5P_5+\cdots,& \psi&=\ep^2 C_2+\ep^4 C_4+\cdots,\\
 f&=1+\ep^2F_2+\ep^4F_4+\cdots,&
 z&=1+d_2\ep^2+d_4\ep^4+\cdots,\\
 \beta&=4+\beta_2\ep^2+\beta_4\ep^4+\cdots .
\end{align*}
Here \(F_j(\pm1)=0,\ \Pi P_j=0\). The regular homogeneous kernel of \(L+4\) is spanned by \(x\); \(L-1\) has zero kernel, and \(D\) has constant kernel. This follows from the zonal sphere eigenvalues \(-j(j+d-1)\) in dimensions \(d=4,3\). In each metric equation the constant solvability component determines \(d_j\), and the pole normalization fixes the constant of \(F_j\). The coefficient equations below admit exact polynomials; their uniqueness in the regular class follows from these kernels, so algebraic solving is not a Galerkin approximation.

At second order,
\[
 DF_2+d_2+\frac{\kappa}3(1-3x^2)=0,\quad
 (L-1)C_2=x^2/2.
\]
Thus \(F_2=(1-x^2)/80,\ d_2=-1/120,\ C_2=-1/11-x^2/22\).
At cubic order \((L+4)P_3+S_3=0\) with
\[
 S_3=3(1-x^2)F_2'+(\beta_2+4d_2)x-\lambda x^3-A_p xC_2 .
\]
For the round measure \(\Pi x=1,\ \Pi x^3=3/7\), so \(\Pi S_3=0\) gives
\begin{equation}\label{beta2}
 \beta_2=\frac{16\kappa}{21}+\frac{3\lambda}{7}-\frac{17A_p}{154}
 =\frac{61}{210}-\frac{17A_p}{154}.
\end{equation}
At \(\alpha=0\) the decoupled heavy field can be set to zero; \eqref{beta2} recovers the single-field result \((6\lambda+32\kappa_{\rm BD})/14\) in \cite[Eq.~(20)]{BD}, using their convention \(\kappa_{\rm BD}=8\pi G/3=\kappa/3\) and \(\xi=-\beta\). For the present branch \(\beta_2=0\) uniquely at positive \(A_p=671/255\). At this value
\[
 P_3=-\frac{89}{4080}x^3+\frac{89}{9520}x .
\]
The metric correction corresponds to \(z=1-\kappa\ep^2/12+O(\ep^4)\), hence \(\ell=1-\kappa\ep^2/24+O(\ep^4)\). In the frequency notation \(\theta=(1+\delta)\tau\) the correct sign is \(\delta=+\kappa\ep^2/24+O(\ep^4)\); \(\theta\) traverses the fixed interval more rapidly as the proper pole separation shrinks.

\section{The fifth-order solvability condition}
Freeze \(A_p=671/255,\ \beta_2=0\). The fourth-order heavy-field equation is
\[
 (L-1)C_4+3(1-x^2)F_2'C_2'-xP_3-d_2(C_2+x^2/2)=0.
\]
For the metric, write \(S_2=1-3x^2\) and
\begin{align*}
 S_4={}&(1-x^2)(2P_3'+A_p(C_2')^2)-4xP_3+\lambda x^4/4\\
 &+A_pC_2^2/2+A_px^2C_2/2-2d_2x^2 .
\end{align*}
The fourth-order equation is \(DF_4+d_4+d_2F_2+(\kappa/3)(F_2S_2+S_4)=0\), \(F_4(1)=0\).
Solving these polynomial equations gives
\begin{align*}
 C_4&=\frac{673x^4}{1301520}+\frac{67987x^2}{100217040}
       +\frac{15013}{25054260},\\
 F_4&=\frac{301x^4}{718080}-\frac{64201x^2}{100531200}
       +\frac{22061}{100531200},\qquad
 d_4=-\frac{3161}{150796800}.
\end{align*}
At fifth order \((L+4)P_5+S_5=0\), where the complete source is
\begin{align*}
 S_5={}&3(1-x^2)(F_2'P_3'+F_4'-F_2F_2')
      +(\beta_4+4d_4)x+4d_2P_3\\
      &-\lambda(3x^2P_3+d_2x^3)-A_p(xC_4+P_3C_2+d_2xC_2).
\end{align*}
In particular the heavy-field kinetic correction in \(S_4\) and the metric derivative quotient are retained. Exact integration with \(\Pi\) gives
\[
 \Pi S_5=\beta_4-\frac{1492}{715275}.
\]
For verification, the regular projection-free correction is
\[
 P_5=\frac{102821x^5}{187418880}+
      \frac{48156181x^3}{89211386880}
      -\frac{678119609x}{1873439124480}.
\]
The first script checks the equations exactly by clearing denominators in \eqref{fixed1}--\eqref{fixed3}, verifies endpoint and projection normalizations, and checks the physical Friedmann constraint \eqref{fixedC} through fourth order. These identities can also be checked by polynomial expansion and the elementary moments
\[\Pi x^{2j+1}=15/[(2j+3)(2j+5)].\]
By the analytic branch established above, the vanishing Fredholm projection yields \eqref{answer}, including the remainder and the sign. This proves Theorem~\ref{thm} in the specified local class.

\section{Independent conformal-gauge check}
A distinct representation checks the moving-pole contributions. Use \(a=e^\sigma\sin\vartheta\), \(\dd\tau=e^\sigma\dd\vartheta\), fixing \(\vartheta=\pi/2\) at the equator by
\[
 \log\tan(\vartheta/2)=\int_T^\tau \frac{\dd t}{a(t)}.
\]
This is regular at the poles: \(a(t)=t+O(t^3)\), hence \(1/a(t)=1/t+\) an odd regular analytic remainder. It follows that \(\tan(\vartheta/2)\) is a nonzero constant times \(t\) times an even analytic factor. Thus \(\sigma\) is regular and analytic in squared pole distance and parameters. The conformal round projection, denoted \(s\), satisfies \(s=\ep+O(\ep^3)\). At \(\beta_2=0\), reparametrization leaves the first quartic coefficient invariant.

Write \(x=\cos\vartheta\) in this section, \(\widetilde D=(1-x^2)\partial_x^2-2x\partial_x\), retaining \(L\) as above. From \(\dot a=x-(1-x^2)\sigma'\) and the exact Einstein equations one obtains
\begin{align*}
 L\phi+2(1-x^2)\sigma'\phi'+e^{2\sigma}(\beta\phi-\lambda\phi^3-A_p\phi\psi)&=0,\\
 L\psi+2(1-x^2)\sigma'\psi'-e^{2\sigma}(\psi+\phi^2/2)&=0,\\
 \widetilde D\sigma+e^{2\sigma}-1+\tfrac\kappa3(K_x+e^{2\sigma}W)&=0 .
\end{align*}
The physical constraint is
\[
 [x-(1-x^2)\sigma']^2=1+\tfrac\kappa3(1-x^2)
   [K_x/2-e^{2\sigma}(3/\kappa+W)] .
\]
The kernel of \(\widetilde D+2\) is odd, so its regular even sector is invertible. Expand \(\sigma=s^2S_2+s^4S_4+\cdots,\ \phi=sx+s^3P_3+s^5P_5+\cdots,\ \psi=s^2C_2+s^4C_4+\cdots\); the symbols now denote conformal-gauge coefficients. At order two,
\(S_2=1/120-x^2/40,\ C_2=-x^2/22-1/11\). The cubic projection is \(-\Pi[2(1-x^2)S_2'+8S_2x-\lambda x^3-A_pxC_2]\), reproducing \eqref{beta2}. At the same tuned coupling the unique regular polynomial solutions are
\[
 P_3=-7x^3/204+x/68,\quad
 C_4=269x^4/162690+137x^2/715836+6793/3579180,
\]
\[
 S_4=2627x^4/2692800-x^2/1360-1/179520 .
\]
The conformal fifth-order source independent of the mass coefficient is
\begin{align*}
 Z_5={}&2(1-x^2)(S_2'P_3'+S_4')+8S_2P_3+8(S_4+S_2^2)x\\
      &-\lambda(3x^2P_3+2S_2x^3)-A_p(xC_4+P_3C_2+2S_2xC_2).
\end{align*}
The second script solves these equations independently and finds \(-\Pi Z_5=1492/715275\). It also checks the constraint through order four. The two coordinates have different field/metric polynomials, but the requested coefficient agrees by the amplitude relation. The physical frequency sign is confirmed by
\[\ell=\pi^{-1}\int_0^\pi e^\sigma\dd\vartheta=1-s^2/240+O(s^4).\]

\section{Scope}
The result establishes one compact, regular local reflected branch at a fixed degenerate parameter point. The positive sign does not decide a global first-order transition, existence of a false vacuum, action dominance or the full fluctuation negative-mode count. Indeed static elimination of \(\chi\) produces the effective quartic coefficient \(\lambda/4-\alpha^2/8\), which is negative at the tuned coupling; the polynomial cannot be assumed a global decay potential. No such interpretation is required for the local analytic argument. The two exact scripts are included to reproduce all finite algebra; neither numerical fitting nor an unconstrained gravitational approximation enters the proof.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation. Human checking and understanding cover some, but not all, parts of the work; comprehensive human verification is not claimed.

\end{document}